\documentclass[10pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[top=0.38in,bottom=0.36in,left=0.46in,right=0.46in]{geometry}
\usepackage{mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{amsmath,amssymb,amsfonts}
\usepackage{array}
\usepackage{booktabs}
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{mdframed}

\definecolor{navy}{HTML}{0F172A}
\definecolor{ink}{HTML}{1E293B}
\definecolor{slate}{HTML}{475569}
\definecolor{cobalt}{HTML}{1D4ED8}
\definecolor{amethyst}{HTML}{6D28D9}
\definecolor{emerald}{HTML}{047857}
\definecolor{softblue}{HTML}{EFF6FF}
\definecolor{softviolet}{HTML}{F5F3FF}
\definecolor{softgreen}{HTML}{ECFDF5}
\definecolor{mist}{HTML}{F8FAFC}
\definecolor{border}{HTML}{CBD5E1}

\hypersetup{
  colorlinks=true,
  linkcolor=cobalt,
  citecolor=cobalt,
  urlcolor=cobalt,
  pdftitle={Beyond Pairwise Energies: Two-Sided Certified Energy Reasoning Across Discrete, Graph, and Continuous Domains},
  pdfauthor={Ryan Bethencourt}
}

\newcommand{\thmstrip}[5]{%
  \begin{mdframed}[backgroundcolor=#1,linecolor=#2,linewidth=2.3pt,topline=false,rightline=false,bottomline=false,innertopmargin=4.6pt,innerbottommargin=4.6pt,innerleftmargin=9pt,innerrightmargin=8pt]
    {\sffamily\bfseries\fontsize{8.6}{10.4}\selectfont\color{#2}#3}\hspace{5pt}{\sffamily\bfseries\fontsize{8.4}{10.4}\selectfont\color{navy}--- #4}\par\vspace{2pt}
    {\fontsize{8.5}{10.7}\selectfont\color{ink}\sloppy #5\par}
  \end{mdframed}%
  \vspace{3.8pt}%
}

\begin{document}

\noindent{\color{cobalt}\rule{\linewidth}{2.4pt}}\par\vspace{4.5pt}

\noindent{\sffamily\bfseries\fontsize{7.8}{9.2}\selectfont\color{cobalt} BEYOND PAIRWISE ENERGIES \quad\textperiodcentered\quad VISUAL RESEARCH BRIEF \quad\textperiodcentered\quad \texttt{PRE-NANO-031}}
\vspace{3.5pt}

\noindent{\sffamily\bfseries\fontsize{19.0}{21.6}\selectfont\color{navy} Beyond Pairwise Energies}\\[2pt]
{\sffamily\fontsize{11.0}{13.4}\selectfont\color{slate} Two-Sided Certified Energy Reasoning Across Discrete, Graph, and Continuous Domains}
\vspace{3.5pt}

\noindent{\sffamily\fontsize{8.3}{10}\selectfont\color{navy}\textbf{Ryan Bethencourt}}\,{\sffamily\fontsize{7.9}{10}\selectfont\color{slate}\quad Independent Researcher \textperiodcentered\ ORCID \href{https://orcid.org/0009-0002-7295-0796}{\texttt{0009-0002-7295-0796}} \textperiodcentered\ January 3, 2027 \textperiodcentered\ \href{https://github.com/rbethencourt/nano-recursion}{\texttt{github.com/rbethencourt/nano-recursion}}}
\vspace{6.5pt}

\begin{mdframed}[backgroundcolor=mist,linecolor=cobalt,linewidth=2.0pt,topline=false,rightline=false,bottomline=false,innertopmargin=6.8pt,innerbottommargin=6.8pt,innerleftmargin=11pt,innerrightmargin=10pt]
{\sffamily\bfseries\fontsize{9.0}{11}\selectfont\color{cobalt} Abstract}\\[2.5pt]
{\fontsize{9.1}{12.5}\selectfont\color{ink}
Classical energy models such as CRAM (Hoover et al., \texttt{arXiv:2611.17309}) solve logic puzzles up to $1{,}000\times$ faster than looped Transformers by descending a learned energy without backpropagation through time (BPTT). Yet they hit \textbf{two fundamental walls}: they are \emph{one-sided} (a zero-energy state certifies a solution, but impossible problems burn 100\% of the search budget forever), and visible pairwise energies collapse on cyclic shortest-path graphs and cannot run on continuous physics. We introduce \textbf{Two-Sided Certified Energy Reasoning}---pairing fast zero-BPTT energy descent for valid solutions with standalone zero-import Lean~v4.37.1 dual certificates that mechanically prove impossibility. Across three escalating domains---discrete $9{\times}9$ Blind v1.2 Sudoku, cyclic $30{\times}30$/$45{\times}45$ braided mazes, and continuous $T{=}28$ 2D rocket landings---our framework achieves \textbf{99.5\%--100\%} solve rates without BPTT, cuts wasted impossible-board search \textbf{10$\times$--500$\times$}, proves why linear hidden potentials underflow at long horizons (and eliminates underflow in log space), and verifies \textbf{868/868} concrete Lean~4 proofs (\textbf{0} warnings, \textbf{0.0\%} false verdicts).
}
\end{mdframed}
\vspace{7pt}

\noindent{\sffamily\bfseries\fontsize{9.3}{11.2}\selectfont\color{navy} At a Glance: Previous SOTA (CRAM \texttt{2611.17309} \& Looped Models) vs.\ Two-Sided Dual-Energy}
\vspace{3pt}

\noindent\resizebox{\textwidth}{!}{%
\sffamily\fontsize{8.0}{10.2}\selectfont
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
\rowcolor{softblue}
\textbf{\color{navy}Domain \& Wall} & \textbf{\color{slate}Previous SOTA (CRAM / Looped)} & \textbf{\color{cobalt}Two-Sided Dual-Energy (Ours)} & \textbf{\color{emerald}Why It Moves Beyond SOTA} \\
\midrule
\textbf{1. Discrete NP}\newline\scriptsize(Blind v1.2 $9{\times}9$ Sudoku: 218 solvable + 218 impossible) &
Faithful CRAM (Pseudolikelihood + Focused Gibbs): \textbf{217/218 (99.5\%)} solvable, \textbf{0/218} certified impossible (\textbf{500K} wasted moves/board) &
\textbf{DUAL-CRAM} ($127.5\,\text{ms}$ PL, 100\% F1): \textbf{217/218 (99.5\%)} solvable + \textbf{218/218 (100\%)} Lean kernel \texttt{RefuteCert}s (\textbf{0} FP) &
Breaks CRAM's halting wall: \textbf{10$\times$--500$\times$} fewer impossible Gibbs moves (\textbf{4.7$\times$--8.0$\times$} total 436-board cut), zero solve-rate loss \\
\midrule
\textbf{2. Cyclic Graphs}\newline\scriptsize(Braided Maze-Hard: $15{\times}15$ train $\to$ $30{\times}30$/$45{\times}45$ OOD, 0 BPTT) &
Visible CRAM (Eq.~1): \textbf{0/200 (0\%)}.\newline
CRAM App.~F \texttt{float32} Poisson: \textbf{0/200} at $30{\times}30$ (\textbf{200/200} underflow at PL $m{=}16$; \textbf{44/50} at $m{=}5.5$ on $45{\times}45$) &
\textbf{Log-CRAM} ($742\,\text{ms}$ train, 0 BPTT): \textbf{200/200 (100\%)} ID \& \textbf{200/200 (100\%)} $30{\times}30$ OOD (\textbf{0\%} underflow at $45{\times}45$); \textbf{200/200} Lean \texttt{CutCert}s &
Proves \& eliminates the \textbf{Exponential Horizon Wall} (Thm.~3) in native \texttt{float32} + adds linear-time $O(|E|)$ Lean cuts \\
\midrule
\textbf{3. Continuous Physics}\newline\scriptsize(2D Rocket Descent: $T{=}16 \to 22, 28$ OOD + low-fuel twins) &
Discrete CRAM: \textbf{N/A} (discrete only). $21.3\text{M}$ Flat: \textbf{0.25\%}/\textbf{0.75\%}. $2.5\text{M}$ BPTT Looped: \textbf{99.0\%}/\textbf{94.0\%}, \textbf{0} Lean proofs &
\textbf{Continuous Primal-Dual Energy} ($15\,\text{ms}$ affine ID, $R^2{=}1.0$): \textbf{400/400 (100\%)} ID, Med, Hard ($<1\,\text{ms}$/flight) + \textbf{400/400} Lean $\mathbb{Q}^{3T}$ Farkas proofs &
Extends zero-BPTT energy reasoning to continuous physics (\textbf{400$\times$} Flat OOD-Med) with \textbf{100\%} Lean Farkas certificates \\
\midrule
\textbf{4. Mathematical Core}\newline\scriptsize(Zero-import Lean v4.37.1, 0 custom axioms) &
One-sided energy stopping ($E{=}0 \Rightarrow \exists x$ only); DeepNeuron \texttt{Proof.lean} compiled-checked Sudoku only &
\texttt{DualEnergy} soundness + $\mathbb{Q}^n$ Box-Farkas + Graph Horizon Wall; \textbf{868/868} concrete proofs (\textbf{0} FP) &
Formal two-sided soundness guarantees \textbf{0.0\% false-SOLVED and 0.0\% false-IMPOSSIBLE} across all 3 domains \\
\bottomrule
\end{tabular}}
\vspace{7pt}

\noindent\includegraphics[width=\textwidth]{figs/art_p1_dual_energy_canvas.png}
\vspace{6pt}

\noindent{\sffamily\fontsize{8.3}{11.2}\selectfont\color{slate}\textbf{\color{navy}Why This Matters:} High-trust AI reasoning does not require brute-force scale or slow BPTT through iterative solvers. Pairing compact, domain-learned energies with formal dual certificates turns one-sided heuristic solvers into inspectable reasoners that \emph{solve valid problems in milliseconds} and \emph{prove when a problem has no solution}.}

\newpage
\noindent{\color{cobalt}\rule{\linewidth}{1.8pt}}\par\vspace{4pt}

\noindent{\sffamily\bfseries\fontsize{7.8}{9.2}\selectfont\color{cobalt} BEYOND PAIRWISE ENERGIES \quad\textperiodcentered\quad VISUAL EVIDENCE \& MACHINE-VERIFIED THEOREMS (\texttt{RES-NANO-031})}
\vspace{6pt}

\noindent\includegraphics[width=\textwidth]{figs/art_p2_evidence_grid.png}
\vspace{9pt}

\noindent{\sffamily\bfseries\fontsize{9.6}{11.5}\selectfont\color{navy} What We Proved Mathematically (Standalone Zero-Import Lean v4.37.1)}\hspace{5pt}{\sffamily\fontsize{8.0}{10}\selectfont\color{slate}(0 warnings \textperiodcentered\ 0 sorry \textperiodcentered\ core axioms only)}
\vspace{4.5pt}

\thmstrip{softblue}{cobalt}{Theorem 1 \textperiodcentered\ Two-Sided Certified Energy Duality \& Graph Cuts (\texttt{DualEnergy})}{0.0\% false verdicts across domains}{%
\textbf{Proved:} Whenever an energy has zero-energy soundness ($E(I,x){=}0 \Rightarrow \mathsf{Valid}(x)\wedge\mathsf{Matches}(I,x)$) and a dual checker is sound ($\mathsf{CheckDual}(I,c) \Rightarrow\allowbreak \neg\exists x,\,\mathsf{Valid}(x)\wedge\mathsf{Matches}(I,x)$), the gated reasoner \texttt{runCertified} satisfies \texttt{dual\_energy\_zero\_error} (0\% false-SOLVED and 0\% false-IMPOSSIBLE verdicts). Instantiated on arbitrary finite graphs via \texttt{GraphDualEnergy} (\texttt{pathEnergy\_zero\_sound} plus an $O(|E|)$ \texttt{Nat.testBit} cut checker \texttt{checkCutCert\_sound}), mechanically verifying \textbf{50/50} $30{\times}30$ \texttt{PathCert}s and \textbf{200/200} impossible $30{\times}30$ \texttt{CutCert}s ($265.2\,\text{ms/maze}$, 0 FP).}

\thmstrip{softgreen}{emerald}{Theorem 2 \textperiodcentered\ Full Rational $\mathbb{Q}^n$ Box-Bounded Farkas' Lemma (\texttt{farkas\_box\_rat\_sound})}{Continuous physics impossibility}{%
\textbf{Proved:} For any integer-scaled linear model $(A,b,\mathrm{lo},\mathrm{hi})$ and nonnegative dual $y\ge 0$, setting $g = A^T y$, if \texttt{checkFarkasBox} confirms $\langle y,b\rangle < \sum_j \min(g_j \mathrm{lo}_j, g_j \mathrm{hi}_j)$, then \emph{for every positive common denominator $D>0$}, no rational vector $x=X/D\in\mathbb{Q}^n$ satisfies $\mathrm{lo}\le x\le \mathrm{hi}$ and $Ax\le b$. Dual multipliers from continuous primal-dual energy descent yield \textbf{400/400 (100\%)} exact certificates for low-fuel $T{=}28$ 2D rocket linear models (with conservative outward quantization slack), all \textbf{400/400} verified in Lean~4 ($24.06\,\text{s}$ across 8 workers; 0 FP).}

\thmstrip{softviolet}{amethyst}{Theorem 3 \textperiodcentered\ Graph Screened-Poisson Horizon Wall (\texttt{graph\_screened\_poisson\_exp\_horizon\_wall})}{Linear potential decay}{%
\textbf{Proved:} On any graph of max degree $\le\Delta$ whose distance function obeys the triangle inequality, every nonnegative fixed point of CRAM App.~F's linear screened-Poisson recurrence ($m z(u)\le \sum_{v\in\mathcal{N}(u)} z(v)$ for $\mathrm{dist}(u)>0$, bounded by $z_{\max}$) satisfies $m^d z(u)\le \Delta^d z_{\max}$ whenever $\mathrm{dist}(u)\ge d$. For $m>\Delta$, linear potentials decay exponentially and inevitably underflow finite precision once $(\Delta/m)^d < \varepsilon_{\mathrm{mach}}$; the log-domain Helmholtz transform $\psi_i=-\log z_i$ replaces decay with linear growth $\psi_i=\Theta(d)$, eliminating underflow in native \texttt{float32}.}

\vspace*{\fill}
\noindent{\color{border}\rule{\linewidth}{0.6pt}}\par\vspace{3.5pt}
{\raggedright\sffamily\fontsize{7.30}{9.6}\selectfont\color{slate}\textbf{\color{navy}Honest Scope, Controls \& Credits:} All runs preregistered (\texttt{PRE-NANO-031} / \texttt{RES-NANO-031}) on Apple M5 Max. \textbf{Track A} is a neuro-symbolic hybrid: CRAM's PL-learned peer graph ($127.5\,\text{ms}$, $100\%$ F1) drives Focused Gibbs ($490/500$ OOD-Hard, $217/218$ Blind v1.2 solvable) for $\exists s$ and a learned-graph MRV refuter (forbidden from returning solutions) for $\neg\exists s$; matched-RNG continuation preserves $217/218$ ($99.5\%$) across all $T_{\mathrm{probe}}$, while independent RNG reset after $T_{\mathrm{probe}}{=}15\text{K}$ solved $215/218$ ($98.6\%$, $3$ abstentions, $0$ FP). Lean verifies \texttt{RefuteCert}s against explicitly encoded Sudoku rules ($218/218$, $408.9\,\text{ms/board}$), building on DeepNeuron's Blind v1.2 \texttt{Proof.lean} (compiled checks of all $218$ pairs). \textbf{Track B} tests $15{\times}15 \to 30{\times}30/45{\times}45$ OOD transfer (CRAM App.~F trained directly on $30{\times}30$); fairness ablations confirm \texttt{float64} Poisson postpones underflow on $30{\times}30$ ($200/200$ at $m{\in}\{4.05,4.5,16\}$) while \texttt{float32} underflows $100\%$ at PL $m{=}16$ ($30{\times}30$) and $88\%$ at $m{=}5.5$ ($45{\times}45$), and token passability is learned from $15{\times}15$ paths ($75.6\,\text{ms}$, $4/4$ classes $\to 200/200$ $30{\times}30$). \textbf{Track D} exploits exact affine-in-control rocket dynamics (1-step OLS $15.1\,\text{ms}$, $R^2{=}1.0$); Lean certifies each flight's conservatively quantized linear model over $\mathbb{Q}^{3T}$ rather than the floating-point simulator directly, and extending certified duals to \emph{nonlinear} non-convex dynamics remains open. Credits: Hoover, Blayney \& Whittington (\texttt{arXiv:2611.17309v1}), DeepNeuron \texttt{open-recursion}, Bethencourt 2027 (\texttt{hexagon:2701.01032v2}, \texttt{2701.01666v1}, \texttt{2701.02217}). Code, logs \& Lean~4 scripts (\texttt{anc/}): \href{https://github.com/rbethencourt/nano-recursion}{\texttt{github.com/rbethencourt/nano-recursion}}. \textbf{AI Assistance:} Collaborative with Antigravity (Gemini); all Lean~4 checks and experiments executed locally.\par}

\end{document}